\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{enumitem,needspace,xcolor,fancyhdr}
\definecolor{ink}{HTML}{1D4655}
\usepackage[colorlinks=true,allcolors=ink,linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Gaussian fluctuations of quadratic L-values under prescribed splitting conditions},
  pdfauthor={Qian Feng},pdflang={en}}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{Gaussian fluctuations of quadratic \(L\)-values\\under prescribed splitting conditions}
\author{Qian Feng}
\date{\normalsize 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Put \(y=(\log T)(\log_3 T)/1000\), and let \(p\le y\) be prime. We
study the squarefree values
\[
  D=(2n+1)^2-4p,\qquad T\le n<2T,
\]
for which \(p\) splits in \(K_D=\mathbf Q(\sqrt D)\) and every other
prime \(q\le y\) is inert. Write \(\mathcal A_p\) for this family and
\[
  U_p(y)=\left(1-\frac1p\right)^{-1}
  \prod_{\substack{q\le y\\q\ne p\\q\ {\rm prime}}}
  \left(1+\frac1q\right)^{-1}
\]
for the common product of its Euler factors through \(y\). We prove
that \(|\mathcal A_p|=T^{1-o(1)}\) uniformly in \(p\), and that, for
\(D\) chosen uniformly from \(\mathcal A_p\),
\[
  \sqrt{y\log y}\log\!\left(\frac{L(1,\chi_D)}{U_p(y)}\right)
  \ \Longrightarrow\ \mathcal N(0,1)
\]
uniformly for \(p\le y\). Every fixed moment converges to the
corresponding Gaussian moment. In particular, the mean square of the
logarithmic ratio is asymptotic to \(1/(y\log y)\). We also prove that
\(L(1,\chi_D)/U_p(y)\) converges to one in relative probability on
every subfamily of cardinality \(T^{1-o(1)}\). The proof combines
uniform local counting, a moment comparison for the remaining prime
sum, and a short-Euler-product approximation.
\end{abstract}

\par

\section{Introduction}\label{sec:01-introduction}
For a positive fundamental discriminant \(D\), the local Euler factor
of \(L(1,\chi_D)\) depends on whether a prime splits, is inert, or
ramifies in \(\mathbf Q(\sqrt D)\). Fixing these factors through a
growing cutoff isolates the contribution of the remaining primes.

Granville and Soundararajan modeled the distribution of quadratic
\(L\)-values over fundamental discriminants by random Euler
products~\cite{granville2003}. Dahl and Lamzouri established
complex-moment approximations and large- and small-value estimates in
Chowla's family \(D=4m^2+1\)~\cite{dahl2018}. Dahl and Kala extended
distributional results to fixed continued-fraction families of real
quadratic fields~\cite{dahl2018a}. Lamzouri prescribed splitting at a
growing set of small primes in Chowla's family and controlled high
moments of the remaining prime sum to construct large values of
\(L(1,\chi_D)\)~\cite{lamzouri2015}. These works provide the
random-model and moment framework for the present problem.

We impose the local pattern in which one specified prime \(p\) splits
and every other prime through \(y\) is inert. In this parametrized
family, both prime ideals above \(p\) are principal. The cutoff
\(y\) grows with \(T\), and \(p\) may vary throughout the full range
\(p\le y\). Within this conditioned family we prove a central limit theorem for the
remaining Euler factors, with a uniform variance asymptotic and
convergence of all fixed moments. The local conditions select a sparse
subfamily of size \(T^{1-o(1)}\), so a uniform progression count is a
key input to the moment comparison.

Let \(T\) tend to infinity through the positive integers. Write \(\log_j T\)
for the \(j\)-fold iterated natural logarithm of \(T\), and put
\[
 y=(\log T)(\log_3 T)/1000,\qquad
 f_p(n)=(2n+1)^2-4p,
\]
and let \(p\le y\) be prime. Let \(\mathcal A_p=\mathcal A_p(T)\)
consist of the squarefree values \(D=f_p(n)\), \(T\le n<2T\), for which
\(p\) splits and every other prime at most \(y\) is inert in
\(K_D=\mathbb Q(\sqrt D)\). Equivalently, the splitting condition at
\(p\) is \(p\nmid 2n+1\).
Write \(\chi_D=(D/\cdot)\) for the quadratic Kronecker character. The
product of its Euler factors at primes through \(y\) is
\[
  U_p(y)=\left(1-\frac1p\right)^{-1}
       \prod_{\substack{q\le y\\q\ne p\\q\ {\rm prime}}}
       \left(1+\frac1q\right)^{-1}.
\]
When \(p=2\), the distinguished factor is \((1-1/2)^{-1}=2\). For
every other prime through \(y\), the inert Euler factor is
\((1+1/q)^{-1}\). Thus \(L(1,\chi_D)/U_p(y)\) records the contribution
from primes larger than \(y\).
\begin{theorem}\label{thm:main}
Uniformly in the choice of \(p\le y\), one has
\(\lvert\mathcal A_p\rvert=T^{1-o(1)}\). For uniform
\(D\in\mathcal A_p\), put
\[
  X_{T,p}(D)=\sqrt{y\log y}\log\!\left(\frac{L(1,\chi_D)}{U_p(y)}\right).
\]
Then
\[
  X_{T,p}\ \Longrightarrow\ \mathcal N(0,1)
\]
uniformly in \(p\). For every fixed integer \(k\ge1\),
\[
  \mathbb E_{D\in\mathcal A_p} X_{T,p}(D)^k
  \longrightarrow \mathbb E Z^k,
  \qquad Z\sim\mathcal N(0,1),
\]
uniformly in \(p\). Moreover, for any choice of primes \(p=p(T)\le y\)
and subsets \(E_T\subseteq\mathcal A_{p(T)}\) satisfying
\(\log|E_T|/\log T\to1\), the ratio \(L(1,\chi_D)/U_{p(T)}(y)\)
converges to one in probability when \(D\) is chosen uniformly from
\(E_T\).
\end{theorem}

The variance scale comes from the prime-square tail
\(\sum_{q>y}q^{-2}\sim1/(y\log y)\), and the second-moment conclusion
gives the corresponding root mean square error. Both prime ideals above
\(p\) are principal, generated by \((2n+1+\sqrt D)/2\) and its
conjugate. The final assertion follows from a power-saving bound for the
number of exceptions to relative convergence.

The main counting difficulty is the size of the product of the primes
carrying the local conditions: it is too large to average over complete
periods of the trace parameter \(n\). Cochrane, Granville and Zheng
study incomplete character sums with smooth moduli in a general
form~\cite[Theorem~3]{cgz2026}. We factor the modulus into blocks and
use successive differencing to obtain a uniform count on auxiliary
progressions. This count transfers fixed moments of the unprescribed
prime sum to those of independent local variables. Their variance
determines the normalization \(\sqrt{y\log y}\).

Section~\ref{sec:02-family} proves the progression count, removes
square factors, and establishes principality above \(p\).
Section~\ref{sec:03-fluctuations} approximates the remaining Euler
product by a short prime sum and proves the Gaussian moment limits.
A separate argument with a growing even moment gives the power saving
needed for relative convergence on large subfamilies.

\section{Counting discriminants with prescribed splitting}\label{sec:02-family}
We retain the notation of the introduction. We first count trace
parameters satisfying the local conditions on auxiliary progressions,
then show that removing nonsquarefree values has negligible cost.
Let \(B_p\) be the trace parameters in \([T,2T)\) meeting the prescribed
splitting conditions before the squarefree restriction. Thus \(p\nmid2n+1\)
and \((f_p(n)/q)=-1\) at odd primes \(q\le y\) other than \(p\).
The sign at two follows from \(f_p(n)\bmod 8\). Put
\[
 M=T b_p\prod_{\substack{3\le q\le y,\ q\ne p\\q\ {\rm prime}}}
       \frac{1-(p/q)/q}{2},\qquad b_2=1,\quad b_p=1-1/p\quad(p>2).
\]
To impose squarefreeness we will need the density of \(B_p\) on each
residue class on which \(f_p\) vanishes modulo a prime square.
For the complete character sums that arise after differencing, we use
the quadratic case of \cite[Lemma~2.3]{gomez2018}.

\begin{theorem}[Weil bound]\label{thm:weil}
Let \(q\) be an odd prime and \(g\in\mathbb F_q[X]\) a polynomial of
positive degree with \(s\) distinct geometric roots. If \(g\) is not
a constant multiple of a square over \(\overline{\mathbb F}_q\), then
\[
 \left|\sum_{x\in\mathbb F_q}\left(\frac{g(x)}q\right)\right|
 \le (s-1)\sqrt q .
\]
\end{theorem}

\begin{proposition}\label{prop:local}
For each fixed \(A>0\), uniformly for \(d\le(\log T)^A\) with all
prime factors greater than \(y\), and all residue classes \(a\bmod d\),
\[
 \#\{n\in B_p:n\equiv a\bmod d\}
 =\frac{M}{d}\left(1+O_A\!\left(\exp\{-c\log T/\sqrt{\log_2 T}\}\right)\right)
\]
for some \(c>0\), uniformly in \(p\).
\end{proposition}

\begin{proof}
We compute the densities of the prescribed inert signs and recover their
product on an interval by successive differencing. Each difference
removes a group of primes until the remaining character sum can be
completed. We then impose the trace condition at \(p\).

\smallskip\noindent
\emph{Local densities.}
Let \(Q\) be the product of the odd primes up to \(y\) other than \(p\).
Products indexed by \(\ell\) in this proof run over primes. For
\(\ell\mid Q\), write \(\chi_\ell\) for the Legendre symbol modulo \(\ell\),
extended by zero, and put
\(i_\ell(t)=\mathbf{1}_{\{\chi_\ell(f_p(t))=-1\}}\).
There are \(\ell-1\) pairs \((x,z)\) in \(\mathbb F_\ell^2\) with
\((x-z)(x+z)=4p\), one for each nonzero choice of \(x-z\).
Counting instead by \(x\), and using the bijection \(t\mapsto 2t+1\), gives
\[
 \sum_{t\bmod\ell}\chi_\ell(f_p(t))=-1.
\]
The polynomial \(f_p\) has \(z_\ell=1+(p/\ell)\) roots in
\(\mathbb F_\ell\). Hence the mean of \(i_\ell\) is
\[
 \delta_\ell=\frac{\ell-z_\ell+1}{2\ell}
            =\frac{1-(p/\ell)/\ell}{2}\ge\frac13 .
\]
Write \(\rho=\prod_{\ell\mid Q}\delta_\ell\), so \(M=T b_p\rho\).
We use \(\log Q\le4y\) and \(\pi(Y)\ll Y/\log Y\), where
\(\pi(Y)\) counts the primes up to \(Y\). Indeed, the primes in
\((R,2R]\) divide \(\binom{2R}{R}\le4^R\) for integers \(R\ge1\).
Summing over powers of two up to \(Y\) gives
\(\sum_{\ell\le Y}\log\ell\le 2Y\log4\). Each prime above \(\sqrt Y\)
contributes at least \(\tfrac12\log Y\), which gives the bound for \(\pi(Y)\).

\smallskip\noindent
\emph{Centered sums on a progression.}
Let \(I\) be an interval of \(N\) consecutive integers with
\(T^{3/4}\le N\le 2T\), and let \(s,b\) be integers with \((s,Q)=1\).
Write \(\mathbb E\) for a uniform average over the indicated finite set.
For \(g(t)=f_p(st+b)\), set \(F_\ell(t)=i_\ell(st+b)-\delta_\ell\).
Each \(F_\ell\) is bounded in absolute value by one and has mean zero
modulo \(\ell\), since \(s\) is invertible there. Expanding gives
\[
 \mathbb E_{t\in I}\prod_{\ell\mid Q}i_\ell(st+b)
 =\sum_{m\mid Q}\left(\prod_{\ell\mid Q/m}\delta_\ell\right)
                \mathbb E_{t\in I}\prod_{\ell\mid m}F_\ell(t).
\]
The term \(m=1\) is \(\rho\). For \(1<m<N^{1/8}\) the product has
mean zero modulo \(m\) by the Chinese remainder theorem. Its interval
mean is at most \(m/N\) in absolute value by discarding complete periods.

For \(m\ge N^{1/8}\), multiply prime factors of \(m\) until their
product \(m_0\) first reaches \(N^{1/8}\). Since \(y\le N^{1/24}\)
for large \(T\), we have \(N^{1/8}\le m_0\le N^{1/6}\).
Group the remaining primes into products \(m_1,\ldots,m_k\), ending
each group when its product first reaches \(N^{1/4}\) or the primes
run out. Thus \(m=m_0m_1\cdots m_k\), with the \(m_i\) pairwise coprime.
Each \(m_i\) for \(1\le i\le k\) is at most \(N^{1/3}\), and all
except possibly the last are at least \(N^{1/4}\). In particular,
\[
 k\le 1+\frac{4\log Q}{\log N}\le 1+\frac{64}{3000}\log_3 T,
 \qquad J=2^k\le\sqrt{\log_2 T}
\]
for all sufficiently large \(T\). This includes \(k=0\).

\smallskip\noindent
\emph{Removing the factors \(m_1,\ldots,m_k\).}
Put \(H=\lfloor N^{1/4}\rfloor\) and \([H]=\{1,\ldots,H\}\).
Suppose \(u,v\) are real functions on the integers bounded in absolute
value by one and \(u\) has period \(e\le N^{1/3}\). Averaging shifts
by \(he\), \(h\in[H]\), changes the interval mean of \(uv\) by at most
\(2He/N\). By periodicity the shifted average is
\(\mathbb E_{t\in I}u(t)\mathbb E_{h\in[H]}v(t+he)\).
Cauchy--Schwarz bounds its square by the mean square of the inner
average. On expanding this square, the diagonal contributes at most
\(1/H\). In each off-diagonal term, translating the interval by the
smaller shift costs at most \(2He/N\) and leaves a pair of arguments
at distance \(he\), where \(h\) is the shift difference. Each positive
difference occurs in at most \(2H\) ordered pairs. Since
\(1/H+He/N\ll N^{-1/5}\), we obtain, with an absolute \(C_0\),
\begin{equation}\label{eq:family-shift}
 \left|\mathbb E_{t\in I}u(t)v(t)\right|^2
 \le C_0\left(N^{-1/5}+
 \mathbb E_{h\in[H]}\left|\mathbb E_{t\in I}v(t)v(t+he)\right|\right).
\end{equation}

For \(0\le j\le k\), \(\boldsymbol h\in[H]^j\), and
\(\varepsilon\in\{0,1\}^j\), put
\(w_\varepsilon=\sum_{i=1}^j\varepsilon_i h_i m_i\). Define
\[
 A_j=\mathbb E_{\boldsymbol h\in[H]^j}
 \left|\mathbb E_{t\in I}
   \prod_{\ell\mid m_0m_{j+1}\cdots m_k}
   \prod_{\varepsilon\in\{0,1\}^j} F_\ell(t+w_\varepsilon)\right|.
\]
Thus \(A_0\) is the absolute interval mean for \(m\). At stage \(j<k\)
take for \(u\) the factors indexed by \(\ell\mid m_{j+1}\), which have
period \(m_{j+1}\). In \eqref{eq:family-shift} the remaining factors
occur at both the old shifts and those shifts plus \(h_{j+1}m_{j+1}\).
Averaging over the first \(j\) shifts and using Cauchy--Schwarz gives
\begin{equation}\label{eq:family-recursion}
 A_j^2\le C_0\bigl(N^{-1/5}+A_{j+1}\bigr).
\end{equation}

\smallskip\noindent
\emph{The complete correlations modulo \(m_0\).}
After \(k\) differences the integrand has period \(m_0\). Replacing its
interval mean by the mean over a period costs at most \(2m_0/N\).
For fixed \(\boldsymbol h\) the complete mean factors as
\(\prod_{\ell\mid m_0} C_\ell(\boldsymbol h)\), where
\[
 C_\ell(\boldsymbol h)=\mathbb E_{t\bmod\ell}
                  \prod_{\varepsilon\in\{0,1\}^k} F_\ell(t+w_\varepsilon).
\]
Fix \(\ell\mid m_0\) and average \(\boldsymbol h\) over
\(\mathbb F_\ell^k\). For distinct \(\varepsilon,\eta\), the difference
\(w_\varepsilon-w_\eta\) is uniform modulo \(\ell\), since some
coefficient is \(\pm m_i\) with \(\ell\nmid m_i\). The polynomial
\(g\) has two distinct roots over \(\overline{\mathbb F}_\ell\), since
\(\ell\nmid 2ps\). Two translates of \(g\) share a root only when the
difference of their shifts equals a difference of these roots. There
are at most three such differences. Outside a proportion at most
\(3\binom{J}{2}/\ell\) of shift tuples, the polynomial
\(G(t)=\prod_\varepsilon g(t+w_\varepsilon)\) therefore has \(2J\)
simple geometric roots. For these tuples Theorem~\ref{thm:weil} gives
\[
 \left|\mathbb E_{t\bmod\ell}\chi_\ell(G(t))\right|
 \le (2J-1)/\sqrt{\ell}.
\]

To pass from the character to the centered indicator, use
\[
 F_\ell(t)=-\tfrac12\chi_\ell(g(t))+
       \tfrac12-\delta_\ell-\tfrac12\mathbf{1}_{\{g(t)\equiv0\bmod\ell\}} .
\]
The correction to \(-\chi_\ell(g(t))/2\) has mean absolute value at
most \(2/\ell\), since \(\lvert\tfrac12-\delta_\ell\rvert=1/(2\ell)\)
and \(g\) has at most two roots in \(\mathbb F_\ell\). Both functions
are bounded by one in absolute value. Replacing the \(J\) factors one
at a time changes the complete mean by at most \(2J/\ell\) in total,
and the resulting product is \((-1/2)^J\chi_\ell(G(t))\).
On the exceptional tuples we use \(|C_\ell|\le1\). Together these
bounds give, with an absolute \(C_1\),
\[
 \mathbb E_{\boldsymbol h\in\mathbb F_\ell^k}|C_\ell(\boldsymbol h)|
 \le \frac{3\binom{J}{2}+2J}{\ell}+\frac{2J-1}{\sqrt\ell}
 \le \frac{C_1 J^2}{\sqrt\ell}.
\]
For \(\boldsymbol h\) uniform modulo \(m_0\) in each coordinate, the
residues at its prime factors are independent by the Chinese remainder
theorem. On \([H]\) every residue modulo \(m_0\) has frequency at
most \(2/m_0\), since \(H\ge m_0\). The average of
\(\prod_{\ell\mid m_0}|C_\ell|\) over \([H]^k\) is therefore at most
\(2^k\) times its average modulo \(m_0\). It follows that
\[
 A_k\le \frac{2m_0}{N}
       +2^k(C_1J^2)^{\omega(m_0)}m_0^{-1/2},
\]
where \(\omega(m_0)\) counts the prime divisors of \(m_0\).
The inequality \(\omega(m_0)!\le m_0\) gives
\(\omega(m_0)\ll\log m_0/\log_2 m_0\). As
\(\log(C_1J^2)=O(1+\log_3 T)=o(\log_2 m_0)\), the second term is
\(m_0^{-1/2+o(1)}\), uniformly. The bounds on \(m_0\) now give
\(A_k\le N^{-1/30}\) for large \(T\). Choose an absolute \(C_2\ge1\)
with \(C_2^2\ge C_0(1+C_2)\). Backward induction in
\eqref{eq:family-recursion} gives
\[
 A_j\le C_2 N^{-1/(30\cdot 2^{k-j})}\qquad (0\le j\le k).
\]

\smallskip\noindent
\emph{The count in a residue class.}
Since \(N\ge T^{3/4}\) and \(J\le\sqrt{\log_2 T}\), the bound for
\(A_0\) and the complete-period bound for \(m<N^{1/8}\) give an error
\(O(\exp\{-c_0\log T/\sqrt{\log_2 T}\})\) for each \(m>1\), with
an absolute \(c_0>0\). There are at most \(2^{\pi(y)}\) terms and
\(\rho\ge3^{-\pi(y)}\). Since
\[
 \pi(y)\ll\frac{(\log T)\log_3 T}{\log_2 T}
       =o\!\left(\frac{\log T}{\sqrt{\log_2 T}}\right),
\]
the interval mean of \(\prod_{\ell\mid Q}i_\ell(st+b)\) is
\(\rho(1+O(\Delta))\), where
\(\Delta=\exp\{-c\log T/\sqrt{\log_2 T}\}\) for an absolute \(c>0\).

Take any \(d\le T^{1/5}\) with all prime factors greater than \(y\).
The progression \(n=a+dt\) in \([T,2T)\) has \(T/d+O(1)\) terms.
For odd \(p\) the condition \(p\mid 2n+1\) singles out one class
modulo \(pd\) within this progression, with \(T/(pd)+O(1)\) terms.
Both slopes are coprime to \(Q\), and both lengths lie in
\([T^{3/4},2T]\) for large \(T\), since \(p\le y\).
Subtracting the second count when \(p\) is odd gives the factor \(b_p\).
For \(p=2\) every trace is odd. As \(b_p\ge2/3\) and \(d/T=o(\Delta)\)
uniformly in this range, the endpoint errors are absorbed, giving
\begin{equation}\label{eq:family-progressions}
 \#\{n\in B_p:n\equiv a\bmod d\}
 =\frac{M}{d}\bigl(1+O(\Delta)\bigr)
 \qquad(d\le T^{1/5},\ \ell\mid d\ \Longrightarrow\ \ell>y).
\end{equation}
This includes \(d\le(\log T)^A\) for each fixed \(A\) and all
sufficiently large \(T\).
\end{proof}

\begin{proposition}\label{prop:family}
The proportion of \(n\in B_p\) for which \(f_p(n)\) is not squarefree
is \(O(1/(y\log y))\). The remaining \(n\) give distinct positive
fundamental discriminants. Both primes above \(p\) are principal.
\end{proposition}

\begin{proof}
We count small prime-square divisors on their root progressions.
For larger primes we count in the whole interval, using generators of
norm \(p\) when the prime exceeds \(T^{2/3}\). The same norm identity
will give the prime ideals above \(p\) for the surviving discriminants.

\smallskip\noindent
\emph{Square divisors at primes up to \(T^{2/3}\).}
For \(n\in B_p\), \(f_p(n)\) is odd and prime to \(p\), since
\(f_p(n)\equiv(2n+1)^2\bmod p\). The inert signs exclude all other
prime divisors up to \(y\). For a prime \(r>y\), the congruence
\(f_p(t)\equiv0\bmod r\) has \(1+(p/r)\) roots. At each root
\(4(2t+1)\not\equiv0\bmod r\), so
\[
 f_p(t+rj)\equiv f_p(t)+4(2t+1)rj\pmod{r^2}
\]
vanishes for exactly one \(j\bmod r\). For \(y<r\le T^{1/10}\),
the estimate \eqref{eq:family-progressions} in the proof of
Proposition~\ref{prop:local}, with the same \(\Delta\), gives
\[
 \#\{n\in B_p:r^2\mid f_p(n)\}
 =\bigl(1+(p/r)\bigr)\frac{M}{r^2}\bigl(1+O(\Delta)\bigr).
\]
These primes account for \(O(M/(y\log y))\) parameters, since summing
\(\pi(2^{j+1}y)/(2^j y)^2\) over \(j\ge0\) gives
\(\sum_{r>y,\ r\ {\rm prime}}r^{-2}\ll1/(y\log y)\).
For \(T^{1/10}<r\le T^{2/3}\), the two possible root classes contain
at most \(2(T/r^2+1)\) integers of \([T,2T)\). Summing over this
range costs \(O(T^{9/10}+T^{2/3})\).

\smallskip\noindent
\emph{Square divisors at primes above \(T^{2/3}\).}
Write \(f_p(n)=b r^2\) for such a divisor. Then
\(1\le b<16T^{2/3}\), since \(2n+1<4T\). For large \(T\) we have
\(4p<4n+1\), so
\[
 (2n)^2<f_p(n)<(2n+1)^2 .
\]
In particular \(b\) is nonsquare. Fix \(b\) and take \(\sqrt b>0\).
The element
\[
 \theta=\frac{2n+1+r\sqrt b}{2}\in\mathbb Q(\sqrt b)
\]
satisfies \(X^2-(2n+1)X+p=0\), so it is integral of norm \(p\).
Its ideal in the maximal order has index \(p\). Each ideal of this
index has residue field \(\mathbb F_p\) and contains \(p\). Three
distinct such ideals would give, by the Chinese remainder theorem,
a quotient of size \(p^3\) of the maximal order modulo \(p\), which
has only \(p^2\) elements.
The bounds on \(\sqrt{f_p(n)}\) give \(2T<\theta<4T\). If two distinct
such generators give the same ideal, their larger-to-smaller ratio
\(u\) is a unit of norm one with \(1<u<2\). Its trace \(u+u^{-1}\)
is an integer greater than two, forcing \(u\ge(3+\sqrt5)/2\).
Thus each ideal yields at most one \(\theta\), and its trace \(2n+1\)
determines \(n\). Summing over \(b\) costs \(O(T^{2/3})\).

Taking \(d=1\) in Proposition~\ref{prop:local} gives
\(|B_p|\sim M\). Since \(M\ge (2/3)T\,3^{-\pi(y)}=T^{1-o(1)}\)
and \(y\log y=T^{o(1)}\), the losses above \(T^{1/10}\) are
\(o(M/(y\log y))\). Together with the count on the root progressions
this gives the asserted proportion.

\smallskip\noindent
\emph{Discriminants and prime ideals.}
Each squarefree \(D=f_p(n)\) is positive and congruent to one modulo
four. It is therefore the fundamental discriminant of
\(\mathbb Q(\sqrt D)\), and the strict increase of \(f_p(n)\) on our
interval gives distinct \(D\). The integer
\[
 \alpha=\frac{2n+1+\sqrt D}{2}=n+\frac{1+\sqrt D}{2}
\]
generates the maximal order over \(\mathbb Z\), with minimal polynomial
\(X^2-(2n+1)X+p\). Reducing the order modulo a prime \(q\) therefore
gives the quotient of \(\mathbb F_q[X]\) by this polynomial. An odd
prime \(q\le y\) other than \(p\) is inert precisely when the
discriminant \(D\) of the polynomial satisfies \((D/q)=-1\). For odd
\(p\) we have \(D\equiv5\bmod8\) and the polynomial modulo two is the
irreducible \(X^2+X+1\). For \(p=2\) we have \(D\equiv1\bmod8\).

At \(p\) the polynomial factors as \(X(X-(2n+1))\) modulo \(p\),
with distinct roots exactly when \(p\nmid 2n+1\). Thus the squarefree
parameters of \(B_p\) give precisely \(\mathcal A_p\). The ideals
\((\alpha)\) and \((\bar\alpha)\) both have norm \(p\) and their
product is \((p)\). They are distinct because a common prime ideal
would contain \(\alpha+\bar\alpha=2n+1\), whereas its intersection
with \(\mathbb Z\) is \(p\mathbb Z\).
\end{proof}

\section{The tail of the Euler product}\label{sec:03-fluctuations}

We retain the notation of the introduction and of Section~\ref{sec:02-family}.
For \(D\in\mathcal A_p\) the Euler factors through \(y\) have product
\(U_p(y)\). Indeed the factor at \(p\) is \((1-1/p)^{-1}\), and each
other factor is \((1+1/q)^{-1}\). We compute the moments of the remaining
prime sum and count the traces for which its absolute value exceeds a
fixed threshold. Throughout this section \(q\) runs over primes,
and we write \(V=1/(y\log y)\).

We use the prime number theorem in the form
\(\pi(t)\sim t/\log t\), where \(\pi(t)\) counts the primes at most
\(t\).

\begin{proposition}\label{thm:euler}
Put \(Z=(\log T)^{128}\). Outside \(O(T^{1/2})\) discriminants in
\(\mathcal A_p\),
\[
 \log\frac{L(1,\chi_D)}{U_p(y)}
 =\sum_{y<q\le Z,\ q\ {\rm prime}}\frac{\chi_D(q)}{q}
   +O\!\left(\frac1{y\log y}\right).
\]
\end{proposition}

Take \(Q=17T^2\), \(A=8\), and cutoff \(Z\) in the short Euler product
of Granville and Soundararajan \cite[Proposition~2.2, (2.1)]{granville2003}.
For large \(T\) we have \(A\le\log_2 Q\) and \(Z\le Q/2\).
Proposition~\ref{prop:family}
gives distinct fundamental discriminants, so the characters are primitive
of distinct conductors \(D<(4T)^2<Q\). The estimate omits at most
\(Q^{2/8}=O(T^{1/2})\) characters. Its relative error at \(Z\) is
\[
 \ll \frac{(1+\log^2 Z)\log Q}{Z^{1/32}}
 \ll \frac{(\log_2 T)^2}{(\log T)^3}=o(V).
\]
On taking logarithms, the terms of degree at least two in the factors
above \(y\) contribute \(O(\sum_{q>y}q^{-2})\). For \(y\le w\le Z\),
partial summation gives
\[
 \sum_{q>w}\frac1{q^2}
  =2\int_w^\infty\frac{\pi(t)}{t^3}\,dt-\frac{\pi(w)}{w^2},
 \qquad
 \sum_{y<q\le w}\frac1q
  =\int_y^w\frac{\pi(t)}{t^2}\,dt+\frac{\pi(w)}w-\frac{\pi(y)}y.
\]
By the prime number theorem, \(\pi(t)=(1+o(1))t/\log t\). Since
\(\int_w^\infty dt/(t^2\log t)\sim 1/(w\log w)\), the integral and
endpoint in the first identity contribute \(2/(w\log w)\) and
\(-1/(w\log w)\), respectively, to leading order. In the second identity
the endpoints are \(O(1/\log y)\), and replacing \(\pi(t)\) by
\(t/\log t\) in the integral costs at most
\[
 \sup_{t\ge y}\left|\frac{\pi(t)\log t}{t}-1\right|
 \log\frac{\log Z}{\log y}=o(1),
\]
since \(\log Z/\log y\to128\). We obtain, uniformly for \(y\le w\le Z\),
\begin{equation}\label{eq:fluctuations-prime-sums}
 \sum_{q>w}\frac1{q^2}\sim\frac1{w\log w},\qquad
 \sum_{y<q\le w}\frac1q=\log\frac{\log w}{\log y}+o(1).
\end{equation}
The first estimate at \(w=y\) bounds the higher prime powers by \(O(V)\).

We also need a bound at the exceptional characters. For every
\(D\in\mathcal A_p\) we have
\begin{equation}\label{eq:fluctuations-exceptional}
 \left|\log\frac{L(1,\chi_D)}{U_p(y)}\right|\ll\log T.
\end{equation}
For the upper bound, the partial sums of \(\chi_D\) are bounded by \(D\)
by periodicity. Summing its Dirichlet series to \(D\) and using partial
summation in the tail gives \(L(1,\chi_D)\ll 1+\log D\).

For the lower bound, consider the principal ideals generated by
\(\alpha=a+b\sqrt D\) with \(a,b\) integers, \(b\ge1\), and
\(2b\sqrt D<a\le3b\sqrt D\). These generators are totally positive
and \(2\le\alpha/\alpha'\le3\), where the prime denotes conjugation.
If two generate the same ideal, their ratio \(u\) is a totally positive
unit. Hence \(u'=u^{-1}\) and \(2/3\le u/u'=u^2\le3/2\).
Its integral trace \(u+u^{-1}\) lies
in \([2,3)\), so \(u=1\). Thus each \(b\) gives \(\gg b\sqrt D\)
distinct ideals of norm at most \(9b^2D\), with no repetitions across \(b\).
For real \(s>1\), the Euler factors of \(\zeta(s)L(s,\chi_D)\) count
integral ideals by norm. Keeping these principal ideals gives
\[
 \zeta(s)L(s,\chi_D)
 \gg \frac{\sqrt D}{(9D)^s}\sum_{b\ge1} b^{1-2s}
 = \frac{\sqrt D}{(9D)^s}\zeta(2s-1).
\]
Divide by \(\zeta(s)\) and let \(s\downarrow1\). The quotient
\(\zeta(2s-1)/\zeta(s)\) tends to \(1/2\), giving
\(L(1,\chi_D)\gg D^{-1/2}\). Together with
\(\lvert\log U_p(y)\rvert\ll 1+\sum_{q\le y}1/q\), this proves
\eqref{eq:fluctuations-exceptional}.

\begin{lemma}\label{lem:fluctuations-moment-comparison}
Let \(p\le y\) be prime, let \(y\le w\le Z\) with \(Z\) as in
Proposition~\ref{thm:euler}, and choose independent uniform residues
\(u_q\bmod q\) for \(y<q\le Z\). Put
\[
 X_q=\left(\frac{f_p(u_q)}q\right),\qquad
 S_w(n)=\sum_{w<q\le Z}\frac1q\left(\frac{f_p(n)}q\right),\qquad
 S_w^*=\sum_{w<q\le Z}\frac{X_q}q.
\]
Then for every integer \(j\ge1\),
\[
 \left|\frac1T\sum_{T\le n<2T} S_w(n)^j-\mathbb E[(S_w^*)^j]\right|
 \le \frac{Z^j}{T}\left(\sum_{w<q\le Z}\frac1q\right)^j .
\]
For each fixed integer \(j\ge1\) there is a \(c_j>0\) such that,
uniformly in \(p\) and \(w\),
\[
 \frac1{|B_p|}\sum_{n\in B_p} S_w(n)^j
 =\mathbb E[(S_w^*)^j]
  +O_j\!\left(\exp\{-c_j\log T/\sqrt{\log_2 T}\}\right).
\]
\end{lemma}

\begin{proof}
In the expansion of the \(j\)-th power, a tuple \(q_1,\ldots,q_j\)
gives a product of Legendre symbols of absolute value at most one.
It is periodic modulo the product \(d\) of the distinct primes in the
tuple. By the Chinese remainder theorem its average over a period is
\(\mathbb E[X_{q_1}\cdots X_{q_j}]\), including when primes repeat.
Each residue occurs \(T/d+O(1)\) times on the full interval, with
rounding error at most one. Thus the error in the average is at most
\(d/T\le Z^j/T\).

For fixed \(j\) we have \(d\le(\log T)^{128j}\). Apply
Proposition~\ref{prop:local} at \(d\) and at \(1\) to see that each
residue has probability
\(d^{-1}(1+O_j(\exp\{-c_j\log T/\sqrt{\log_2 T}\}))\) on \(B_p\).
Summing over residues bounds the error in the tuple average by
\(O_j(\exp\{-c_j\log T/\sqrt{\log_2 T}\})\).
In both averages the sum of the tuple weights is
\((\sum_{w<q\le Z}1/q)^j\), whose base is bounded by
\eqref{eq:fluctuations-prime-sums}. This proves both estimates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We compute fixed moments on \(B_p\) using the prime sums of
Lemma~\ref{lem:fluctuations-moment-comparison}, pass to the squarefree
traces and their \(L\)-values, and use a growing moment on the full
interval to bound deviations on subfamilies.

\smallskip\noindent\emph{Size of the family.}
Proposition~\ref{prop:local} at \(d=1\) gives \(|B_p|\sim M\).
Each odd-prime factor in \(M/T\) is at least \(1/3\), and \(b_p\ge2/3\).
Thus \(\log(T/M)\ll1+\pi(y)=O(y/\log y)=o(\log T)\),
using the standard bound \(\pi(y)\ll y/\log y\).
By Proposition~\ref{prop:family} the squarefree traces correspond
bijectively to \(\mathcal A_p\) and have proportion \(1-O(V)\) in
\(B_p\). It follows that \(|\mathcal A_p|\sim M=T^{1-o(1)}\) uniformly
in \(p\).

\smallskip\noindent\emph{Fixed moments of the prime sum.}
For \(y<q\le Z\) the map \(u_q\mapsto 2u_q+1\) permutes the residues.
The equation \(b^2=a^2-4p\) has \(q-1\) solutions \((a,b)\bmod q\),
since \((a-b)(a+b)=4p\) and each nonzero \(a-b\) determines \(a+b\).
It also has \(q+\sum_{a\bmod q}(\frac{a^2-4p}{q})\) solutions.
Counting the zeros of \(a^2-4p\) gives the second of the identities
\[
 \mathbb E X_q=-\frac1q,\qquad
 \mathbb E X_q^2=1-\frac{1+(\frac pq)}q.
\]
Thus \(\mathbb E S_y^*=-\sum_{y<q\le Z}q^{-2}=O(V)\). Independence
and \eqref{eq:fluctuations-prime-sums} give
\[
 \operatorname{Var}(S_y^*)
   =\sum_{y<q\le Z}\frac{1+O(1/q)}{q^2}\sim V,
\]
since \(Z\log Z/(y\log y)\to\infty\). These estimates are uniform in \(p\).

Write \(W_q=(X_q-\mathbb E X_q)/(q\sqrt V)\) for \(y<q\le Z\).
Then \(|W_q|\le h=2/(y\sqrt V)=o(1)\) and
\(\sum_q\mathbb E W_q^2\to1\), with sums over this prime range.
Expand the \(j\)-th moment of \(\sum_q W_q\) for fixed \(j\ge1\),
grouping the positions in a tuple by equality of their primes. A singleton
block gives zero by centering and independence. For a block of size
\(e\ge2\),
\[
 \sum_q|\mathbb E W_q^e|\le h^{e-2}\sum_q\mathbb E W_q^2.
\]
Multiplying these bounds shows that every partition containing a block
of size at least three and no singleton contributes \(o(1)\). For a
partition into \(m\) pairs, the sum of variance products over distinct
primes is \((\sum_q\mathbb E W_q^2)^m+o(1)\). Indeed, forcing two
pair indices to coincide costs a factor at most
\(\max_q\mathbb E W_q^2\le h^2\) times
\((\sum_q\mathbb E W_q^2)^{m-1}\). Thus each pairing contributes
\(1+o(1)\). The resulting moments tend to zero in odd degree and to
\((2m)!/(2^m m!)\) in degree \(2m\). The zeroth moment is one.

Adding the normalized mean \(O(\sqrt V)\) preserves these limits by
the binomial formula. The estimate on \(B_p\) in
Lemma~\ref{lem:fluctuations-moment-comparison} still has error \(o(1)\)
after multiplication by \(V^{-j/2}\). Thus \(S_y(n)/\sqrt V\) has the
same limiting moments on \(B_p\).

\smallskip\noindent\emph{Moments on the squarefree discriminants.}
Write \(Y_0=S_y(n)/\sqrt V\). With \(n\) uniform on \(B_p\), the
contribution of the discarded traces to the \(j\)-th moment is at most
\[
 \bigl(\mathbb E_{B_p}|Y_0|^{2j}\bigr)^{1/2}
 \mathbb P_{B_p}\bigl(f_p(n)\text{ is not squarefree}\bigr)^{1/2}
 \ll_j \sqrt V .
\]
Conditioning on the remaining proportion \(1-O(V)\) therefore gives the
same moment limits on \(\mathcal A_p\). For \(D=f_p(n)\) in this family put
\(Y=V^{-1/2}\log(L(1,\chi_D)/U_p(y))\). Off the exceptional set in
Proposition~\ref{thm:euler} we have \(Y=Y_0+O(\sqrt V)\). The binomial
formula and the bounded even moments of \(Y_0\) show that replacing
\(Y_0^j\) by \(Y^j\) there changes its average over the family by
\(O_j(\sqrt V)\). On the exceptional set, \eqref{eq:fluctuations-exceptional}
and \(|S_y(n)|\le\sum_{y<q\le Z}1/q\ll1\) bound the contribution of
either power in absolute value by
\[
 \ll_j \frac{T^{1/2}}{|\mathcal A_p|}
              \left(\frac{\log T}{\sqrt V}\right)^j=o(1).
\]
This proves the claimed moment convergence. For real \(t\), Taylor's
formula for \(e^{itY}\) through degree \(2m-1\) bounds the limsup of
the expected absolute remainder by
\(\lvert t\rvert^{2m}/(2^m m!)\), using the limiting \(2m\)-th moment.
The limiting Taylor polynomials are those of the Gaussian characteristic
function. Letting \(m\to\infty\) proves the asserted convergence in
distribution, uniformly in \(p\).

\smallskip\noindent\emph{A power saving for fixed deviations.}
Fix \(\varepsilon>0\) and put \(\delta=\min(1,\varepsilon/8)\),
\(\ell=\log T\), and \(x=\ell^{1+\delta}\). We have \(y<x<Z\) for large
\(T\). By \eqref{eq:fluctuations-prime-sums},
\[
 |S_y(n)-S_x(n)|\le\sum_{y<q\le x}\frac1q
   =\log(1+\delta)+o(1)<\varepsilon/4.
\]
For the upper range put \(H=\sum_{x<q\le Z}q^{-2}\ll1/(x\log x)\),
so that \(\mathbb E S_x^*=-H\). The second derivative of
\(\log\mathbb E e^{sX_q/q}\) is the variance of \(X_q/q\) under weights
proportional to \(e^{sX_q/q}\). It is at most \(q^{-2}\) since
\(|X_q/q|\le1/q\). Independence and integration from \(s=0\) give
\(\mathbb E e^{s(S_x^*+H)}\le e^{s^2H/2}\) for real \(s\).
Applying the exponential bound with \(s=\pm v/H\) gives
\(\mathbb P(|S_x^*+H|>v)\le 2e^{-v^2/(2H)}\) for \(v>0\).
Integrating against \(2k v^{2k-1}\,dv\) and then restoring the mean yields
\[
 \mathbb E|S_x^*+H|^{2k}\le2(2H)^k k!,\qquad
 \mathbb E|S_x^*|^{2k}\le(CkH)^k \qquad (k\ge1)
\]
with an absolute constant \(C\), since \(H\le1\) for large \(T\).

Take \(k=\lfloor\ell/(2048\log\ell)\rfloor\). Then
\(Z^{2k}\le T^{1/8}\) and \(kH\ll\ell^{-\delta}\).
Lemma~\ref{lem:fluctuations-moment-comparison} on the full interval
bounds the error in the \(2k\)-th moment by \(T^{-7/8}C_1^{2k}\)
for an absolute \(C_1\). Markov's inequality now gives
\[
 \frac1T\#\{T\le n<2T:|S_x(n)|>\varepsilon/2\}
 \le (C_\varepsilon\ell^{-\delta})^k + T^{-7/8+o(1)}.
\]
The first term is \(T^{-\delta/2048+o(1)}\) for fixed \(\varepsilon\).
Off the analytic exceptional set the error in Proposition~\ref{thm:euler}
is smaller than \(\varepsilon/4\) for large \(T\). Adding its
\(O(T^{1/2})\) discriminants to the interval count therefore gives
\[
 \#\left\{D\in\mathcal A_p:
       \left|\log\frac{L(1,\chi_D)}{U_p(y)}\right|>\varepsilon\right\}
 \ll_\varepsilon T^{1-c_\varepsilon},
 \qquad c_\varepsilon=\delta/4096 .
\]
All constants here are uniform in \(p\). Dividing by the size of any
subfamily of cardinality \(T^{1-o(1)}\) gives a proportion tending to
zero. Exponentiating yields convergence of \(L(1,\chi_D)/U_p(y)\) to
one in relative probability on that subfamily.
\end{proof}

\begin{corollary}[Class number times regulator]
Write \(h_D\) for the ordinary class number and \(R_D\) for the
logarithm of the fundamental unit modulo signs. On \(\mathcal A_p\),
\[
  \sqrt{y\log y}\log\!\left(\frac{2h_D R_D}{\sqrt D\,U_p(y)}\right)
  \ \Longrightarrow\ \mathcal N(0,1),
\]
uniformly in \(p\), with convergence of all fixed integral moments
of nonnegative order.
\end{corollary}
\begin{proof}
The analytic class number formula gives \(2h_D R_D=\sqrt D\,L(1,\chi_D)\).
Substitution in Theorem~\ref{thm:main} gives the assertion.
\end{proof}
This identity controls the product \(h_D R_D\). Separating the class
number would require information about the regulator on the same family.

\section*{Acknowledgements}
This work was developed with assistance from Pharos, an AI agent system
for mathematical research built on Rethlas~\cite{Ju+26} and Danus.
The system contributed to the mathematical arguments and the
preparation of the manuscript.

\end{document}